\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Classical GHZ on affine question sources},pdfauthor={Mack Grenfell},pdfsubject={Parallel repetition and additive energy. Developed and written with OpenAI Codex under the direction of Mack Grenfell},linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}

\newcommand{\nn}[1]{\lVert#1\rVert}

\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\usepackage{booktabs}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.2ex plus -.4ex minus -.2ex}{1.1ex plus .2ex}{\normalfont\large\bfseries\color{coal}}}
\makeatother
\newcommand{\F}{\mathbb F_2}
\newcommand{\val}{\operatorname{val}}

\newcommand{\I}{\mathcal I}

\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Classical GHZ on affine question sources\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
Suppose the questions in a repeated GHZ game satisfy a system of binary
linear equations. We compute the classical probability of winning every
round for uniform questions subject to the equations. Count the independent directions that can be added to either input
separately while preserving the equations. The optimum equals the ordinary
value for that many rounds. Each equation can reduce
this dimension by at most two, and this bound is sharp. We also show that above
$3n/2$ bits of entropy, adding two independent samples from any law on
winning pairs increases entropy by a fixed fraction of the excess.
This gives a bound on additive quadruples with the same threshold.\par
\endgroup

\section{How many rounds remain?}

Put $V=\F^n$. Three players receive $x,y,x+y$ respectively. Each returns
a vector in $V$ using only the local question. Write
\[
 e(x,y)=f(x)+g(y)+h(x+y)+(x\lor y)
\]
for the error, with bitwise OR. The players win every round precisely
when $e=0$. For a law $\mu$ on $V^2$ let $\val(\mu)$ be the largest
probability of this event. Fixing all random coins reduces the
optimization to deterministic tables. Write $\omega_n$ for the value
on uniform independent inputs and put $\omega_0=1$.

\begin{theorem}\label{main}
Let $H\le V^2$ have dimension $m$, let $u\in V^2$, and put
\[
 K=\{v\in V:(v,0),(0,v)\in H\},\qquad r=\dim K .
\]
For the uniform law on $u+H$,
\[
 \val(U_{u+H})=\omega_r,\qquad
 \max_{\dim H=m}\val(U_{u+H})=\omega_{\max(0,\,2m-3n)}.
\]
Thus the largest dimension of an affine source admitting perfect play
is $\lfloor 3n/2\rfloor$.
\end{theorem}

For example, the single constraint $x_2=y_1$ on two rounds permits
perfect play. Write $x=(a,c)$ and $y=(c,b)$. The first player can
return $(a\lor c,0)$ and the second $(0,c\lor b)$. The third returns
zero. By contrast, the constraint $x_1=y_1$ leaves one ordinary round.
Both sources have eight equally likely pairs.

Holmgren and Raz \cite[Proposition 5.2]{hr} embed a single round in
many coordinates after conditioning on a translate of a power subspace.
The four pairs obtained by adding one nonzero common direction to either input
form the bow tie of Girish et al.\ \cite[Definition 10]{gir}.
Here the whole space of such directions determines the simultaneous
value, even for equations coupling the two inputs.

A second question concerns the set of pairs won by one fixed strategy.
How close can it be to a subspace? Theorem~\ref{main} gives a sharp
cutoff for containing a whole affine space. Theorems~\ref{growth}
and~\ref{energy} show what survives above that cutoff for arbitrary
sets of wins, measured by entropy growth and additive energy.

\newpage
\section{Separating the questions}

We prove a version allowing the referee to check only a linear image
$Te=0$, for a binary linear map $T:V\to W$. Denote the corresponding
value by $\val_T$. The players still see their entire questions.

\begin{proposition}\label{rank}
On $u+H$ let $\mu$ be uniform conditional on each coset of $K^2$ of
positive mass. The coset probabilities are arbitrary. Then
\[
                       \val_T(\mu)=\omega_{\dim T(K)} .
\]
\end{proposition}

\begin{proof}
First change $h(z)$ by $z$ to replace OR by coordinatewise product
$x\odot y$. Translating the inputs by $a,b$ adds only
$x\odot b+a\odot y+a\odot b$, a sum of local terms. We may take $u=0$.

We recall the common change of basis from \cite[Section 2]{four}.
For $D\in\mathrm{GL}(V)$ one has
\[
 (Dx)\odot(Dy)+D(x\odot y)=q(x+y)+q(x)+q(y),\qquad
 q_i(x)=\sum_{j<k}D_{ij}D_{ik}x_jx_k.
\]
Indeed the diagonal terms cancel. Applying $D$ to each reply and adding
$q$ of its original question therefore transforms the error to $De$.
This is reversible, with the test changed to $TD^{-1}$.

Use a basis of $K$ starting with a complement of $K\cap\ker T$ in $K$,
followed by a basis of the intersection. Extend to $V$ and use the
preceding transformation to make these the coordinate axes. We keep
the names $H,K,T$ in the new coordinates. If $L$ spans the last $n-r$
axes, then
\[
                H=K^2\oplus H_0,\qquad H_0=H\cap L^2,
\]
since both $K$ components can be subtracted independently.

We claim that the $L$ coordinates can be solved perfectly. On $H_0$
the kernels of the three observations consist respectively of vectors
$(0,a),(b,0),(c,c)$ belonging to $H_0$. Their sum is direct. A relation
forces $a=b=c\in K\cap L=0$. Take bases of the three kernels and
complete their union to a basis of $H_0$. Each player knows every
coefficient outside its own kernel block, since its observation
determines the coset modulo that kernel. Any two coefficients are
therefore known together to at least one player. Each product coordinate
is quadratic in these coefficients. Assign each monomial to one player
who knows it and add the assigned terms locally.

Put $s=\dim T(K)$. Use an optimal ordinary strategy on the first $s$
coordinates, ignore the next $r-s$, and use the perfect solution on $L$.
This wins with probability $\omega_s$ since $T$ kills the ignored
coordinates. Conversely freeze the $L$ pair and the ignored pairs.
The first $s$ input pairs remain uniform. Choose a linear map
$R:W\to\F^s$ sending the images of the first $s$ basis vectors to
the corresponding unit vectors. Applying $RT$ to the replies turns
a passing test into a win in these $s$ rounds, after absorbing the
fixed contribution of the frozen target into one reply. Averaging
proves the upper bound.
\end{proof}

\newpage
\section{The dimension bound and its equality case}

Write $c=2n-m$. Take $c$ independent defining equations for $H$,
in matrix form $Ax+By=0$, and set
\[
             Dv=(Av,Bv)\in\F^c\oplus\F^c .
\]
Then $K=\ker D$. In particular $r\ge(n-2c)_+$, where $z_+=\max(z,0)$.
The values $\omega_j$ are nonincreasing by freezing extra rounds
and projecting answers. Also $\omega_1=3/4$, since the four equations
for a single round sum to a contradiction and zero replies win three
pairs in the product convention.

\begin{proof}[Proof of Theorem~\ref{main}]
Apply Proposition~\ref{rank} with $T$ the identity. For $2c\le n$,
make $D$ onto by taking $c$ disjoint copies of the two-round example
on page one and leaving $n-2c$ free rounds. For smaller dimensions
take subspaces of a perfect source of dimension $\lfloor3n/2\rfloor$.
Such a source uses $\lfloor n/2\rfloor$ copies of the example and,
for odd $n$, one last coordinate with $y_n=0$. Perfect play restricts
to every subset. This attains the bound in every dimension.
\end{proof}

When $2c\le n$, equality $r=n-2c$ holds exactly when $D$ is onto.
In this case choose preimages of the two standard coordinate blocks
of its range and append a basis of $K$. In these coordinates the
first block of $x$ equals the second block of $y$. Thus every source
of minimum $r$ has the paired form up to translation and
a common basis change. In particular, for even $n$ this classifies
all perfect sources of dimension $3n/2$. This classification concerns the minimum dimension of $K$.
It requires no assumption of strict decrease of the ordinary values.

\begin{corollary}\label{proj}
For a fixed test of rank $k$, the maximum over uniform affine sources
of codimension $c$ is $\omega_{(k-2c)_+}$.
\end{corollary}
\begin{proof}
The codimension of $T(K)$ in $T(V)$ is at most $2c$. Choose coordinates
so the first $k$ axes span a complement to $\ker T$. For $2c\le k$
use the paired construction there and leave all other coordinates
free. Otherwise impose $\lceil k/2\rceil$ equations on those axes,
pairing successive coordinates and fixing the last unpaired $y$ bit
if needed. Then $K\subseteq\ker T$. Further independent constraints
can only shrink $K$.
\end{proof}

\topic{What the ordinary game supplies}
From here on fix $0<\lambda\le1/4$ with
$\omega_j\le 2^{-\lambda j}$ for every $j$. Such a constant exists
by Braverman, Khot and Minzer \cite[Theorem 1.1]{bkm}.
Theorem~1 of \cite{rate} gives the optional choice $99564/551569$.
The latter estimate and the lattice strategies of \cite{lat} concern
the unrestricted rate. Our results use an upper bound in one direction
only. They give no improvement to that rate.

\topic{Distance from a subspace}
Write $L=3n/2$, $t=2\lambda$ and take logarithms to base two.
Let $X$ be supported on pairs won by one strategy and let $U_H$
be independent. Put $q=H(X\bmod H)$ and $s=m-H(X\mid X\bmod H)$,
using $H(\cdot)$ for Shannon entropy. Each coset contains at most
$2^m\omega_r$ wins, so $s\ge t(m-L)$. Since $H(X)=m+q-s$,
\[
 2H(X+U_H)-H(X)-m=s+q\ \ge\ \frac{t}{1-t}(H(X)-L)_+ .
\]
Indeed $t(H(X)-L)\le(1-t)s+tq$ and $t\le1/2$. The left side is
twice the entropic Ruzsa distance to $U_H$. We next use the freedom
to choose a penalty in Liao's argument to bound entropy growth directly.

\newpage
\section{Entropy on winning questions}

For a random question pair $X$ let $X'$ be an independent copy and put
$\Delta(X)=H(X+X')-H(X)$. Consider the following information quantity
\[
 \I(X)=\min I(X;S),
\]
where $S$ is a random deterministic strategy jointly distributed with
$X$ and required to win on $X$ almost surely. This is hypergraph entropy
in the sense of \cite[Section 1]{nw}, taking the minimal sets that cannot
be won together as edges. Indeed each strategy specifies an independent
set and each independent set admits a fixed winning strategy. Extending
to maximal sets or selecting representative strategies can only decrease
mutual information by data processing. The
dependence on $X$ is a measure of the information needed to select a
strategy. It is not allowed in the original game.

\begin{theorem}\label{growth}
For any law of $X$ on $V^2$,
\begin{equation}\label{cost}
      \I(X)+C\Delta(X)\ \ge\ t\big(H(X)-L\big),
      \qquad C=8(1-t).
\end{equation}
In particular, if one strategy wins throughout the support, then
$\Delta(X)\ge (t/C)(H(X)-L)_+$.
\end{theorem}

\begin{proof}
For any subspace $H$ as in Theorem~\ref{main} we have
\begin{equation}\label{flat}
                 \I(U_H)=-\log\omega_r\ge t(m-L).
\end{equation}
In fact, conditional on any strategy, at most $2^m\omega_r$ points
remain possible. Conversely take a uniform point in an optimal winning
subset of $H$ and translate it by an independent uniform member of $H$.
The result is uniform on $H$. Given the translation its entropy is
$\log(2^m\omega_r)$, and the translated strategy wins. The last
inequality follows from $r\ge2m-3n$.

We give the exact input from the entropic form of Marton's conjecture
\cite{ggmt}. By Liao \cite[Lemma 7]{liao}, if a continuous
translation-invariant functional $\tau$ of laws on a binary vector space
satisfies
\begin{align*}
 2\tau(X+Y)&\le2\tau(X)+H(X+Y)-H(X),\\
 2\tau(X\mid Z)&\le2\tau(X)+I(X;Z)
\end{align*}
for independent $X,Y$ and arbitrary conditioning $Z$, then
\[
               \min_H 2\tau(U_H)\le 2\tau(X)+8\Delta(X).
\]
Here $\tau(X\mid Z)$ averages the functional of the conditional laws.
We used identical penalties and identical input laws in that lemma.

Take $2\tau=(\I-tH)/(1-t)$, where $H$ in this expression means entropy.
Translation invariance follows by translating the strategies. The
minimum defining $\I$ is over a fixed compact product of simplices,
one distribution on winning strategies for each possible question
pair. Continuity follows by uniform continuity of mutual information
on this compact domain times the simplex of input laws.

Take an optimal pair $(X,S)$ and draw $Y$ independently of the pair. Translate $S$ by $Y$. Its information about $X+Y$
is at most
\[
 I(X+Y;S,Y)=H(X+Y)-H(X\mid S)=\Delta_Y+\I(X),
 \quad \Delta_Y=H(X+Y)-H(X).
\]
Subtracting $t\Delta_Y$ from the increase bound and dividing by
$1-t$ gives the first condition.
\newpage
For conditioning, write $\I(X\mid Z)$ for the average over conditional
laws, just as for $\tau$. We claim
\[
              0\le \I(X)-\I(X\mid Z)\le I(X;Z).
\]
For the left inequality use the optimizing channel from $X$ to $S$
independently of $Z$ given $X$, so $I(X;S\mid Z)\le I(X;S)$.
For the right inequality use the conditional optimizers and bound
$I(X;S)$ by $I(X;S,Z)$. Thus the increase of $2\tau$ under conditioning is at most
$tI(X;Z)/(1-t)\le I(X;Z)$. By \eqref{flat} the minimum of
$2\tau(U_H)$ is at least $-tL/(1-t)$. Liao's inequality now gives
\eqref{cost}. Finally $\Delta(X)\ge0$ by conditioning on $X'$.
\end{proof}

\topic{A stronger external input}
If one uses Song and Yue \cite[Lemma 4.161]{sy}, the same conclusion
holds with $C=3.89509782$. Here are the parameters needed for that
separate implication. The functional $\alpha=\I-H/2$ satisfies their
two-sided condition (Definition 3.6) by the preceding two inequalities
for $\I$. In Definition 4.15 take the observation to be the identity
followed by uniform translation with probability $t$, and a constant
map otherwise. Its law is invariant under precomposition by translations
and the mean image entropy is $tH$. With $t_0=0$ their penalty is
$(\alpha+H/2-tH)/2=(\I-tH)/2$. Apply (32) to the one-member ensemble
consisting of the law of $X$, using (21) and \eqref{flat}. This
refinement depends on their preprint. The proof above is independent
of it.

\section{Additive quadruples}

Let $P\subseteq V^2$ be nonempty. Suppose one fixed distribution on deterministic strategies
wins with probability at least $p>0$ at each point of $P$. Put
\[
        L_p=L+t^{-1}\log(1/p),\qquad a=t/C,\qquad
        \gamma=\frac{a}{2+a}.
\]
For every $X$ supported on $P$, condition this strategy distribution
on winning at the given $X$. The relative entropy from the original
distribution at each point is at most $\log(1/p)$. Its average equals
$I(X;S)$ plus the relative entropy of the resulting strategy marginal
from the original distribution, by the chain rule. Thus
\begin{equation}\label{expand}
                   \Delta(X)\ge a(H(X)-L_p)_+ .
\end{equation}

\begin{theorem}\label{energy}
Let $M=|P|$ and let $E(P)$ count ordered quadruples in $P$ with sum
zero. Then
\[
                   E(P)\le M^3\,2^{-\gamma(\log M-L_p)_+}.
\]
\end{theorem}

\begin{proof}
Take a uniform such quadruple $(A,B,D,F)$ and put $S=A+B=D+F$.
By symmetry write $h=H(A)$, $i=I(A;B)$ and
$H(A,B,D,F)=3h-\delta$. Here $\delta\ge0$ since three entries
determine the fourth. Given $S$, the two pairs are independent and
identically distributed. Thus
\[
 H(S)+H(A\mid S)=2h-i,\qquad H(S)+2H(A\mid S)=3h-\delta.
\]
Apply \eqref{expand} to $A,D$ in each fibre. Since $A+D$ has the
law of $S$, averaging gives
\[
 2\delta-3i=H(S)-H(A\mid S)\ge H(A+D\mid S)-H(A\mid S)
             \ge a(h+i-\delta-L_p).
\]
Consequently $\delta\ge\gamma(h-L_p)_+$. The function
$3h-\gamma(h-L_p)_+$ is increasing, so $h\le\log M$ proves the claim.
\end{proof}

\noindent
For $p=1$ the perfect subspaces in Theorem~\ref{main} have
$\Delta(U_H)=0$ and $E(H)=|H|^3$. Hence $3n/2$ is sharp as a linear
threshold, with equality for even $n$. No optimality of the coefficients
is asserted. The count is in the binary space of question pairs.
The cubic test in \cite{cubic} counts triples of equal differences
in one player's quaternary table, a different statistic.

\newpage
\section{Weights and higher dimensions}

\topic{A weighted version}
For a nonnegative function $w$ on $P$, with counting measure norms,
\[
 Z=\sum_{\substack{x_1,\ldots,x_4\in P\\ x_1+x_2+x_3+x_4=0}}
     \prod_{j=1}^4 w(x_j)
 \ \le\ 2^{\gamma L_p}\,\nn{w}_{4/(3-\gamma)}^4 .
\]
Indeed, if $Z>0$, give each quadruple probability proportional to its
weight. The exchangeability and conditional independence in the proof
of Theorem~\ref{energy} still hold, as the weights factor between the
two pairs for fixed sum. That proof bounds the joint entropy by
$(3-\gamma)H(A)+\gamma L_p$. Adding $4\mathbb E\log w(A)$ gives
an upper bound for $\log Z$. The claim follows by nonnegativity of
relative entropy from the law of $A$ to the law proportional to
$w^{4/(3-\gamma)}$.

\topic{Cubes of lifted winning pairs}

Now take $p=1$ and let $P$ be any nonempty subset of the wins
of a fixed strategy.
Lift each $(x,y)\in P$ to $(x+2f(x),y+2g(y))$ in
$(\mathbb Z/4\mathbb Z)^{2n}$ using digit representatives. These are the negatives of the
corresponding lifts in \cite[Section 2.3]{bkm}. Only injectivity
of reduction modulo two on this set of lifts will matter.

\begin{corollary}
For $d\ge2$ put $k=\lceil\log(d+1)\rceil$. The number of ordered
tuples $(b,v_1,\ldots,v_d)$ for which every
$w(B)=b+\sum_{j\in B}v_j$, $B\subseteq[d]$, is a lift in this set
is at most
\[
                 M^{k+1}\,2^{-\gamma(\log M-L)_+}.
\]
Repeated vertices are allowed.
\end{corollary}
\begin{proof}
Label the $d$ axes by the binary words for $1,\ldots,d$ of length $k$.
Let $B_i$ be the axes with bit $i$ set. The values at the empty set
and at these $k$ sets determine the tuple. Indeed given $b,w(B),w(D)$
we know the parity of $w(B\triangle D)$ by addition, hence the value
itself. Then
\[
         2w(B\cap D)=w(B)+w(D)-w(B\triangle D)+b
\]
determines $w(B\cap D)$ since doubling determines parity. Symmetric
difference and intersection give union and relative complement.
The $B_i$ cover the axes and separate them, so all singletons follow.

The parities at $\varnothing,B_1,B_2,B_1\triangle B_2$ sum to zero.
Thus there are at most $E(P)$ choices for the first three values and
$M^{k-2}$ for the remaining determining values. Apply
Theorem~\ref{energy} with $p=1$.
\end{proof}

\topic{Numerical scale}
With $\lambda=99564/551569$ and Liao's lemma we get
\[
         a=\frac{24891}{352441},\qquad
         \gamma=\frac{24891}{729773}.
\]
Thus at $p=1$ each additional 100 bits of entropy above $3n/2$
give more than seven bits of entropy growth. For a set of size
$2^{3n/2+100}$ the quadruple bound saves more than a factor of ten
over $M^3$.

\newpage
\section*{Verification}

For $n=2$ we optimized directly on all 307 affine sources for all five
answer kernels. We repeated each calculation with integer weights
constant on $K^2$ cosets. Adding a common linear map to all replies
and constants summing to zero allows us to fix the first table on
an affine basis and the second at zero. We enumerated the remaining
entries of both tables modulo the answer kernel and chose a most
frequent required third reply by weight at each question. For $n=3$ we checked consistency of the perfect-play
equations for all 26,387 affine sources and all 16 kernels by binary
elimination. Each equation has a one in the column of each of the
three observed questions, in separate player blocks. When elimination
leaves a zero row, the remaining OR vector must belong to the answer
kernel. For three rounds we did not optimize imperfect play. The program
\texttt{check/finite.py} uses exact arithmetic. None of these checks
enters the proofs.

\noindent{\footnotesize This paper was developed and written with OpenAI Codex under Mack Grenfell's direction. Codex also wrote and ran the finite checks. There has been no human mathematical review or peer review.}
\end{document}